\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,fancyhdr,array}
\definecolor{ink}{RGB}{20,49,71}
\definecolor{accent}{RGB}{0,99,102}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={Ramsey Cayley graphs on the symmetric groups},
pdfauthor={RamseySn project}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\D}{\Delta}
\newcommand{\Sn}{S_n}

\newcommand{\Y}{\mathcal Y}

\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\abs}[1]{\lvert #1\rvert}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Ramsey Cayley graphs on the symmetric groups\par}
\vspace{16pt}
{\normalsize Project coordinated by Bangzhu Li\par}
\vspace{8pt}
{\normalsize 17 December 2026\par}
\end{center}
\vspace{10pt}
\begin{abstract}
Colour each inverse pair of nonidentity permutations independently
and uniformly with one of two colours, using one bit for each involution.
We prove that with high probability every subset of \(S_n\) whose
nontrivial differences have the same colour has size \(O(\log(n!))\).
This gives the symmetric-group case of Alon's conjecture on Ramsey
Cayley graphs. The main step is to count the possible centres of a
cover by right translates of a common set of permutations. We encode
the centres jointly, using sampled differences to recover their action
on points. An adaptive projection inequality converts local records
into a bound on the number of tuples. We use Gupta's quantitative
structure theorem for approximate groups. A Lean~4 formalisation
includes its application and both the random and deterministic
conclusions. Bangzhu Li credits GPT-6.3 Astra Pro with discovering
the new arguments, writing this paper and developing the project's
Lean formalisation.
\end{abstract}

\section{The problem and the result}
All logarithms are to base two unless denoted by \(\ln\).
Permutations act on the left and are composed from right to left.
For \(n\ge2\) write
\[
 N=n!,\qquad L=\log N,\qquad \ell=\floor L,\qquad
 T=\floor{\log\ell},\qquad \tau=\floor{\log n}+2 .
\]
Thus \(L\asymp n\tau\). For a subset \(A\) of a group let
\(\D(A)=A^{-1}A\). Assign independent fair bits to the orbits of
\(g\mapsto g^{-1}\) on \(\Sn\setminus\{1\}\). Join \(a\ne b\) if
the bit at \(a^{-1}b\) is one. The bad event for \(A\) is that
\(\D(A)\setminus\{1\}\) is monochromatic, in either colour.

\begin{theorem}\label{th:main}
There is a positive integer \(C_0\) such that for every integer
\(C\ge C_0\) and all sufficiently large \(n\) depending on \(C\),
writing \(m=C\ell\), we have
\[
  \Prb\big(\exists A\subseteq S_n:\ |A|\ge m,\ A\text{ is bad}\big)
  \le 4(m+3)\,2^{-\floor{m/8}} .
\]
In particular there is a positive integer \(C_1\) such that for
every \(n\ge2\) some undirected Cayley graph on \(S_n\) has both
clique number and independence number at most \(C_1\ell\).
\end{theorem}

A bad set is a clique or an independent set. Each inversion-invariant
colouring occurs with the same probability, since a colouring is
specified by one bit per orbit. The deterministic conclusion answers
Schildkraut's Question~12.7 \cite{Sch}.

\paragraph{Where the extra logarithm enters.}
For a general group of order \(N\), Conlon, Fox, Pham and Yepremyan
\cite[Theorem~1.1]{CFPY} give the random upper bound
\(O(\log N\log\log N)\). This order can be attained on elementary
abelian 2-groups. Their counting theorem \cite[Theorem~1.2]{CFPY}
bounds the number of \(m\)-sets with \(|\D(A)|\le jm\) by
\(N^{O(j+\log m)}(O(j))^m\), applying inversion to exchange the
two conventions for differences. For bounded \(j\), the exponent
of the first factor allows a cost of order \(L\log m\) bits,
whereas a set with only \(O(m)\) differences provides only \(O(m)\)
independent constraints. At \(m=C\ell\) this count is too large.

We first restrict the ambient set, using the action of \(S_n\) on
\(n\) letters. In this paper a \emph{container} is simply a prescribed
set of permutations in which a target can lie.
\begin{theorem}\label{th:container}
For all sufficiently large \(n\) and integers \(1\le j\le\tau^2\) there
is a family \(\Y_j\) of at most \(2^{a j\ell}\) subsets of \(\Sn\),
each of size at most \(n^5\), where \(a\) is absolute. Every nonempty
\(A\subseteq\Sn\) with \(\abs A\le n^{3/2}\) and
\(\abs{\D(A)}\le j\abs A\) lies in a member of \(\Y_j\).
\end{theorem}
The family is fixed before any colouring. Its definition may involve
exhaustive search. A version for \(m\le n^2\) with size bound \(n^7\)
follows from the same estimates. In the application we need only
\(m=C\ell\) and \(j\le 128T\).

\paragraph{Why encode the translates jointly?}
Starting from Gupta's theorem \cite[Theorem~1.1(1)]{Gupta}, we
construct a dictionary \(D\) and a cover by sets \(Da_i\). While the dictionary
has a short description, the number \(s\) of centres can greatly
exceed \(j\). Listing all the centres would cost about \(sL\) bits.
We prove that the tuple of centres chosen \emph{inside} the target set
has only \(2^{O(jL)}\) possibilities. Their inverse images at an output
letter are the coordinates of an adaptive code. A typical local record
does not give any sampled permutation in full.

\paragraph{Why a container can help.}
Uniformly listing all short subsets of all eligible targets is too
expensive. For \(m=C\ell\), take an elementary abelian group \(H\)
generated by \(\ceil{\log m}\) disjoint transpositions and fix
\(B_0\subset H\) of size \(m-z\), where \(z>C/3\) is a fixed integer.
For every \(z\)-set \(X\) outside \(H\),
\[
 \abs{\D(B_0\cup X)}\le |H|+2z(m-z)+z^2\le(2+2z)m .
\]
The logarithm of the number of such \(X\) is \(zL-O_z(1)>m/3\)
eventually. We pay for the doubling parameter in the container count
and choose a witness inside an individual target only when needed.

\paragraph{Proof outline.}
Section~\ref{sec:structure} counts the possible dictionaries.
Sections~\ref{sec:adaptive}--\ref{sec:records} bound the number of
tuples of centres for a fixed dictionary. Section~\ref{sec:prob}
uses the resulting containers in two ways. At bounded doubling we
count a smaller witness inside a container. At intermediate doubling we
count the target itself there. At large doubling the ambient count
in Appendix~\ref{app:count} already suffices.

\section{Finding a common dictionary}\label{sec:structure}
Throughout the structural argument \(m=|A|\ge1\) and
\(\abs{\D(A)}\le jm\). Products of subsets always have the indicated
order.

\begin{lemma}\label{lem:popular}
In any finite group there are symmetric sets \(R,Z_0\) containing
the identity and \(X\subseteq A\) such that
\[
 A\subseteq RX,\quad |X|\le4j^3,\quad R^2\subseteq Z_0R,\quad
 Z_0\subseteq R^3,\quad |Z_0|\le129j^{10},\quad
 |R^4|\le256mj^{15}.
\]
\end{lemma}
\begin{proof}
Put \(\rho=(2j)^{-1}\), \(f(g)=m^{-1}\#\{(a,b)\in A^2:ab^{-1}=g\}\),
and \(S=\{g:f(g)\ge\rho\}\). We have \(\sum f=m\), \(0\le f\le1\),
and \(\sum f^2\ge m/j\), since \(ab^{-1}=cd^{-1}\) is equivalent
to \(c^{-1}a=d^{-1}b\) and Cauchy--Schwarz applies on \(\D(A)\).
The contribution to the second moment off \(S\) is at most \(\rho m\).
Thus \(|S|\ge m/(2j)\), \(S=S^{-1}\), \(1\in S\).

For \(i\ge1\) we claim
\begin{equation}\label{eq:power}
 |S^i|(\rho m)^i\le m^2(jm)^{i-1},\qquad |SA|\le mj/\rho .
\end{equation}
Fix one factorisation \(s_1\cdots s_i\) for each product in \(S^i\).
Write \(s_k=a_kb_k^{-1}\) in all possible ways. The record
\((a_1,b_1^{-1}a_2,\ldots,b_{i-1}^{-1}a_i,b_i)\)
determines the product and therefore the chosen factorisation. Starting
with \(a_1\), use \(b_k=s_k^{-1}a_k\) to recover the representations.
For \(sa\in SA\) fix \(s,a\) and use \((a_1,b_1^{-1}a)\) instead.
These injections prove \eqref{eq:power}.

Take a maximal disjoint family of \(Sx\) with \(x\in X\subseteq A\).
Then \(A\subseteq S^2X\) and \(|X|\le|SA|/|S|\le4j^3\).
Similarly, maximal disjoint \(zS\), \(z\in Z\subseteq S^4\), give
\(S^4\subseteq ZS^2\) and \(|Z|\le |S^5|/|S|\le64j^{10}\).
Set \(R=S^2\) and \(Z_0=Z\cup Z^{-1}\cup\{1\}\).
The last bound follows from \eqref{eq:power} at \(i=8\).
\end{proof}

\paragraph{The external structure input.}
Apply Gupta \cite[Theorem~1.1(1) and \S2.2]{Gupta}, specifically
version~2, to \(R\) with \(K=129j^{10}\). We use precisely the following
consequence for an ordinary group. We obtain nonempty \(P\subseteq R^4\),
a finite set \(W\), and a rank \(r\) satisfying
\begin{equation}\label{eq:gupta}
 R\subseteq WP,\qquad r+\log(2|W|)\le c_0(\log(2j))^{d_0}
\end{equation}
for absolute \(c_0,d_0\). The latter bound follows by inserting
\(K=129j^{10}\) in the polylogarithmic rank and quasipolynomial
covering bounds. The only internal structure of the coset
nilprogression that we need is the following word description.
There are a subgroup \(I\le S_n\), elements \(v_i\in N_{S_n}(I)\)
and positive real numbers \(N_i\) for \(1\le i\le r\) such that
\[
 P=\{w(v)h:h\in I,\ \#_i(w)\le N_i\ \text{for every }i\}.
\]
Here \(w\) ranges over all words in the indexed generators and
their inverses. The count \(\#_i(w)\) combines both signs of formal
index \(i\), even when generator values coincide. In
\(G_0=\langle I,v_1,\ldots,v_r\rangle\) the subgroup \(I\) is normal,
and \(P\) is the full preimage of the corresponding word progression
in \(G_0/I\). In particular \(I\subseteq P\). Inverting a word
preserves all its budgets and
\((wh)^{-1}=w^{-1}(wh^{-1}w^{-1})\), so \(P=P^{-1}\).
Inverting the cover now gives \(R\subseteq PW^{-1}\).
\begin{lemma}\label{lem:kernels}
For every fixed \(d>0\), the number of subgroups of \(S_n\) of order
at most \(n^d\) is \(2^{O_d(n\log n)}\) or less.
\end{lemma}
\begin{proof}
We first give two counts for a fixed abstract group \(F\) of order \(h\).

\emph{Subgroups of fixed index.}
Put \(D=\lfloor\log h\rfloor\). Every subgroup \(H\le F\) of index
\(v\) has at least \((|H|/2)^D\) ordered generating \(D\)-tuples.
Indeed, while the generated subgroup is proper in \(H\), choose the
next term outside it. At least half of \(H\) is available, and the
generated order at least doubles. After reaching \(H\), allow arbitrary
terms of \(H\). If the process had not reached \(H\) by step \(D\),
then \(|H|\ge 2^{D+1}>h\). The sets of generating tuples for distinct
\(H\) are disjoint. Consequently the number of subgroups of index \(v\)
is at most
\[
       h^D/(h/(2v))^D=(2v)^D\le 2^{vD}\le h^v .
\]

\emph{Labelled actions.}
There are at most \(n!2^n h^n\) actions of \(F\) on \(n\) letters.
Specify an ordered composition \(n=\sum_i v_i\) of orbit sizes,
a stabiliser of index \(v_i\) for each orbit, and a labelling of the
disjoint union of their coset spaces. The stabiliser choices cost at
most \(\prod_i h^{v_i}=h^n\).

It remains to count the abstract types occurring in \(S_n\) up to
order \(n^d\). Grow any such group from the identity by adjoining
one generator at a time, retaining only strict inclusions. There are
at most \(d\log n\) steps. Consider one step \(J\le K=\langle J,y\rangle\)
of index \(v=[K:J]\), given the abstract group \(J\).

If \(v>\sqrt n\), specify an embedding of \(J\) in \(S_n\) by the
labelled-action bound and then a permutation \(y\). This determines the
abstract type of \(K\) at cost \(O_d(n\log n)\) bits. There are at most
\(2d\) such steps because the indices multiply to at most \(n^d\).

If \(v\le\sqrt n\), choose a left transversal \(t_1,\ldots,t_v\) of
\(J\) in \(K\), and identify \(t_i x\) with \((i,x)\) for \(x\in J\).
Fix a generating list for the abstract \(J\) of length at most
\(\log |J|\). For each generator \(g\) on this list and for \(g=y\),
record for every \(i\) the pair \((j,z)\) defined by \(gt_i=t_jz\).
The resulting permutation sends \((i,x)\) to \((j,zx)\).
These permutations generate the left regular representation of \(K\).
Hence the records determine its abstract type. This costs
\(O_d(\sqrt n\log^2 n)\) bits per step.

Summing over both kinds of step, including their indices and the length
of the chain, costs \(O_d(n\log n)\) bits. Finally apply the
labelled-action bound to each abstract type. Every subgroup in question
occurs as an image, proving the lemma.
\end{proof}

For \(m\le n^{3/2}\) and \(j\le\tau^2\), eventually
\(|P|\le256mj^{15}\le n^2\). To describe \(P\), record \(I\), the rank \(r\), the
\(r\) lifts in \(\Sn\) and the integer parts of the budgets, truncated
at \(|P|\). Indeed a shortest permitted word for a quotient value has
distinct prefix values in the quotient, since a repeated value permits
a deletion. Every prefix is permitted, so the length is at most
\(|P|/|I|-1\). Evaluate all allowed words and right multiply by \(I\).
This recovers \(P\) without recording \(G_0\). Since
\((\log(2j))^{d_0}=O(j)\), Lemma~\ref{lem:kernels} gives at most
\(2^{O(jL)}\) choices of
\[
 D=PP^{-1},\qquad |D|\le n^4 .
\]
We make no linear bound on \(|W|\).

From \(A\subseteq PW^{-1}X\) partition \(A\) into nonempty pieces
\(A_l\), each in one right translate of \(P\), and choose one
\(a_l\in A_l\). We have
\begin{equation}\label{eq:pieces}
 A=\bigsqcup_{l=1}^s A_l,\quad s\le4j^3|W|,\qquad
 b=d_ba_l\quad(b\in A_l),\qquad d_b=ba_l^{-1}\in D .
\end{equation}
No centre is required to normalise \(I\) or \(D\).

\section{A finite adaptive projection inequality}\label{sec:adaptive}
For fixed projections, Shearer's inequality \cite{CFGS} and the
uniform cover inequality of Bollob\'as and Thomason \cite{BT} relate
the size of a set to the sizes of its coordinate projections.
Here the coordinates revealed by a record may depend on the word
being encoded. The decoder must recover the choice of coordinates
as well as their values. We give a direct multiplicative proof.

\begin{lemma}\label{lem:adaptive}
Fix an integer \(m\ge1\). Encode a finite nonempty set \(\Omega\) injectively by words \(v(x)\)
of length \(d\). For each index \(\alpha\) in a finite set and each
\(x\), send a binary record of length \(l_\alpha(x)\) in a prefix-free
code for that index. The record must determine a set
\(T_\alpha(x)\subseteq[d]\) and \(v(x)\) on this set. Suppose each
coordinate belongs to at least \(m\) sets on every \(x\). Then
\[
 m\log|\Omega|\le
 \frac{1}{|\Omega|}\sum_{x\in\Omega}\sum_\alpha l_\alpha(x).
\]
\end{lemma}
\begin{proof}
Write \(N_i(x)\) for the number of words with the same first \(i\)
letters as \(v(x)\), and \(c_i(x)=N_{i-1}(x)/N_i(x)\) for
\(1\le i\le d\). Each factor is at least one and their product is
\(|\Omega|\). For a set \(F\) of words agreeing on \(T\), we have
\begin{equation}\label{eq:fibre}
 \sum_{x\in F}\prod_{i\in T}c_i(x)\le |\Omega|.
\end{equation}
Indeed the same bound holds inside any prefix class, with that class's
size on the right, when all selected positions come after its prefix.
Induct on \(|T|\), the empty case being immediate. For \(i=\min T\),
split into classes of length \(i-1\). In each such class \(B\), members
of \(F\) lie in a single child \(B'\) if any occur. The induction
bound in \(B'\) for the later factors is \(|B'|\). Multiplication
by the common factor \(|B|/|B'|\) gives \(|B|\). Summing proves
\eqref{eq:fibre}.

Apply \eqref{eq:fibre} separately to the fibre of every record and
use Kraft's inequality, which follows by counting extensions to the
longest code length. For each \(\alpha\),
\[
 \sum_x 2^{-l_\alpha(x)}
       \prod_{i\in T_\alpha(x)}c_i(x)\le|\Omega|.
\]
By arithmetic--geometric mean the product over \(x\) of these
summands is at most one. Multiplying over all \(\alpha\), the
coordinate factors alone have product at least
\(|\Omega|^{m|\Omega|}\). Taking logarithms gives the assertion.
\end{proof}

If a public record has at most \(2^H\) possible values, fix it and
apply the lemma within each nonempty class. A total local length
bound \(mB_0\) per sample gives at most \(2^{H+B_0}\) samples.
The selection itself is part of what must be recovered. For example,
selecting just the zero positions of a binary word reveals a string
of zeros whose values convey no information beyond the selection.

\section{Counting tuples of centres}\label{sec:joint}
\begin{proposition}\label{prop:joint}
Fix \(D\subseteq\Sn\), \(|D|\le n^6\), and integers \(1\le m\le n^2\),
\(1\le j\le\tau^2\), \(s\ge1\). Suppose that
\begin{equation}\label{eq:B}
 B=\max(2,\tau,j,s),\qquad \log B\le c_*(\log(2\tau))^{d_*}
\end{equation}
for fixed constants \(c_*,d_*>0\).
Consider ordered tuples \((a_1,\ldots,a_s)\) admitting some \(m\)-set
\(A\) with \(\abs{\D(A)}\le jm\) and a partition
\(A=\bigsqcup_{l=1}^s A_l\) with \(a_l\in A_l\subseteq Da_l\).
There are at most \(2^{O(jL)}\) such tuples, uniformly
in these parameters.
\end{proposition}

For each tuple fix one witness and all its auxiliary choices, breaking
ties in predetermined orders. Our alphabet at output letter \(y\)
is a column
\[
 v_y=(a_1^{-1}y,\ldots,a_s^{-1}y).
\]
These columns identify the tuple. We describe the public information
and the local records for Lemma~\ref{lem:adaptive}. Uniformly in
\eqref{eq:B}, \(B^a=n^{o(1)}\) and \((\log B)^a=o(\tau)\) for every
fixed \(a>0\). All subsequent assertions hold for sufficiently large
\(n\).

\subsection{Separating light and heavy fibres}
For input \(x\) and output \(y\), set
\[
 F_{xy}=\{b\in A:bx=y\},\qquad w_{xy}=|F_{xy}|,\qquad
 \sum_xw_{xy}=\sum_yw_{xy}=m.
\]
Choose
\[
 q=B^4,\quad u_0=\ceil{m/B^7},\quad
 p=\min(1,B^{12}/m),\quad U=\ceil{100\tau/p}.
\]
A fibre is heavy if \(w_{xy}\ge u_0\). Partition the inputs into
\(q\) numbered blocks \(S\), allowing empty blocks, so that
\begin{equation}\label{eq:balance}
 v_{Sy}:=\sum_{\substack{x\in S\\w_{xy}<u_0}}w_{xy}
 \le 2m/q\qquad\text{for all } S,y .
\end{equation}
Here \(v_{Sy}\) is an integer weight, distinguished from the column
\(v_y\) by the block index. If \(m\le B^7\) every positive fibre is
heavy, and we omit the light records entirely. Otherwise set
\(u=u_0\le2m/B^7\) and assign inputs independently and uniformly.
For fixed \(S,y\) the product of \(1+w_{xy}/u\) over its light
inputs has expectation at most \(\exp(m/(qu))\), by independence.
It is at least \(2^{v_{Sy}/u}\), since \(1+z\ge 2^z\) on
\([0,1]\). The probability of failure is at most
\(\exp(-(2\ln2-1)m/(qu))\). As \(m/(qu)\ge B^3/2\), a union bound
over \(qn\) pairs proves \eqref{eq:balance}. Fix this partition before
sampling any differences.

\subsection{One set of sampled differences}
For \(J\subseteq[s]\) write \(A_J=\bigcup_{l\in J}A_l\).
There exists \(\Gamma\subseteq\D(A)\), \(d=|\Gamma|\), satisfying
the following requirements simultaneously.
\begin{enumerate}
\item \(d\le10pjm\).
\item For each heavy \(F=F_{xy}\) of size \(w\) and every \(J\)
with \(0<|F\cap A_J|\le w/2\), at least \(pw/4\) distinct labels
in \(\Gamma\) have the form \(b^{-1}c\) with
\(b\in F\cap A_J,\ c\in F\setminus A_J\). All these labels fix \(x\).
\item For every such heavy fibre, every \(J\) with
\(|F\cap A_J|>w/2\), and each \(i\in[s]\), at least \(pw/4\)
distinct labels \(a_i^{-1}b\) with \(b\in F\cap A_J\) are in
\(\Gamma\).
\item For every \(v=v_{Sy}\ge U\) and each \(i\), at least \(pv/2\)
distinct labels \(a_i^{-1}b\) with \(b\in A,\ b^{-1}y\in S\)
are in \(\Gamma\).
\end{enumerate}

If \(p=1\) take all differences. Otherwise include each directed
difference independently with probability \(p\). For the second
requirement fix one \(b\) and vary \(c\), obtaining at least \(w/2\)
distinct candidates. For the third, left multiplication is injective.
For the fourth, \(b^{-1}y\) is unique, so there are at least \(v\)
candidates. In particular these counts also justify the case \(p=1\).

For \(z\) candidates, a binomial count \(M\) satisfies
\(\Prb(M<k)\le 2^k(1-p/2)^z\), by taking the moment \(2^{-M}\).
With \(k=\ceil{pw/4}\) this is at most
\(2\exp(-(1-\ln2)pw/4)\) for the two heavy requirements, and
with \(k=\ceil{pv/2}\) it is at most
\(2\exp(-(1-\ln2)pv/2)\) for the light one. We have \(pu_0\ge B^5\)
when \(p<1\). There are at most \(n^2(1+s)2^s\) heavy constraints
and \(qns\) light ones, with \(pU\ge100\tau\). Their total failure
probability tends to zero. Also
\(\E 2^d\le(1+p)^{jm}\), so the first failure probability tends to
zero since \(pjm=jB^{12}\). This proves simultaneous existence.
In particular, a cut may be chosen \emph{after} seeing the sample.

\subsection{What the public record contains}
Number the sample \(g_1,\ldots,g_d\). Record the input partition,
\(d\), and two tables, using empty entries when no witness exists.
\begin{itemize}
\item In row \(i\) and column \(\lambda\), if \(a_i g_\lambda=b\in A_l\),
write \((l,d_b)\).
\item For \((\lambda,l,k)\), if \(b^{-1}c=g_\lambda\) for some
\(b\in A_l,c\in A_k\), choose any one such pair and write
\((d_b,d_c)\).
\end{itemize}
Each dictionary element is given by its index in \(D\). We do not
transmit the \(g_\lambda\). For every nonempty pair entry, whenever
\(g_\lambda x=x\) we have
\begin{equation}\label{eq:transport}
 d_ba_lx=bx=cx=d_ca_kx,\qquad a_kx=d_c^{-1}d_ba_lx.
\end{equation}
The chosen pair may lie outside a fibre that certified the existence
of the entry. Its endpoints have the same piece indices, and the
equation still holds. This is why arbitrary choices of representatives
are safe in a noncommutative group.

Write \(\nu=\ceil{\log n}\). As \(d\le10jB^{12}\), the number of
public bits is at most
\[
 O\big(n\log(2B)+ds^2(\tau+\log(2B))+\log(2jm)\big)=o(L).
\]
Both tables are rectangular. This cost includes the piece indices
of all sampled row entries. No separate list of the \(m\) piece
memberships is needed.

\subsection{Simultaneous merging of heavy fibres}\label{sec:merge}
Fix \(x\) and one dyadic band \(h=2^a u_0\le m\), \(a\ge0\),
with \(h\le w_{xy}<2h\). At most \(m/h\) fibres are in this band.
A list of sample indices defines a graph on \([s]\). For each listed
index add every edge of its nonempty pair entries, in either direction.

\begin{lemma}\label{lem:merge}
There is one list of \(O((jm/h)\log^2(2B))\) indices whose labels
fix \(x\), such that for every fibre in the band some component
\(J_y\) carries strictly more than half of that fibre.
\end{lemma}
\begin{proof}
Start with singleton components. A fibre is unresolved if no component
carries a strict majority. For each unresolved fibre and each component
meeting it, the second sampling requirement gives at least \(ph/4\)
indices joining it to a different component meeting that same fibre.
The eligible indices fix \(x\). There are at most \(sm/h\le B^8\)
such demands. If any demand exists, \(d>0\), and each demand is hit
by a fraction at least \(h/(40jm)\) of all indices.

For completeness, let \(D_0=\ceil{40jm/h}\), \(r=\ceil{\log B}\).
Repeatedly choose an index meeting at least a \(1/D_0\) fraction
of the remaining demands, by averaging. Each group of \(D_0\)
choices at least halves the number remaining, since
\((1-1/D_0)^{D_0}\le e^{-1}\). Thus \(D_0(8r+1)\) choices suffice
in one round. Stop early if none remain. Every index used hits a demand.

For each previously unresolved fibre, every new component meeting
it contains at least two old components meeting it. Their number
therefore at least halves. A majority, once attained, is preserved.
After at most \(r\) rounds all fibres have a majority. For \(s=1\)
the empty list suffices.
\end{proof}

Fix one such list per \(x,h\). For each heavy \(y\) fix a seed
\(\lambda_y\) with \(a_1g_{\lambda_y}=b\in F_{xy}\cap A_{J_y}\),
using the third requirement. Given \(x,y\) and this index, row one
gives \((l,d_b)\), hence \(a_lx=d_b^{-1}y\). The component of \(l\)
is recoverable from the list. Propagating \eqref{eq:transport} along
a fixed spanning tree recovers all \(a_kx\) for \(k\in J_y\).
All paths are consistent with the true images. Neither the location
of the majority nor the fact that a chosen label fixes \(x\) needs
to be separately certified to the decoder.

\section{Local records and the bit count}\label{sec:records}
For \(x\in[n]\) and \(1\le u\le m\) the heavy record selects
\(Y_{x,u}\). For a numbered block \(S\) and \(1\le u\le\floor{2m/q}\)
the light record selects \(V_{S,u}\), where
\[
 Y_{x,u}=\{y:w_{xy}\ge\max(u,u_0)\},\qquad
 V_{S,u}=\{y:v_{Sy}\ge u\}.
\]
These indices are fixed within a public class. Every \(y\) is selected
exactly \(m\) times, since its multiplicity is
\(\sum_{x:w_{xy}\ge u_0}w_{xy}+\sum_S v_{Sy}=m\), by
\eqref{eq:balance}. The same formula holds if the light part is omitted.

Each record begins with the number of selected letters, followed by
the letters and their exact weights in decreasing weight order, breaking
ties by the letter. At most \((n+2)m\) records and \(nm\) selected
occurrences cost \(O(nm\tau)\) bits in total, including empty records,
since \(m\le n^2\). We now show how to supply all \(s\) inverse images
for each selected letter without paying a factor \(s\) in the leading
term.

\subsection{A first-use rule}
Consider a fixed sequence of nodes with nonincreasing positive integer
weights \(w_z\). A node has a set \(E_z\) of keys in a finite universe
\(\mathcal K\). The sets are determined from the header. Each key has
a fixed value, and all keys at a node have the same value, namely the
desired output. Suppose \(|E_z|\ge\gamma w_z\) with \(\gamma>0\).

For threshold \(u\), start with an empty key table and visit the prefix
with \(w_z\ge u\). If \(E_z\) meets the table, read the value of its
least known key. Otherwise read a literal of \(\nu\) bits. In both cases
enter the value for every key in \(E_z\). The decision uses only key
sets and previously processed nodes. It consumes no flag bit.
An induction on the prefix shows that this decodes the values and
leaves any appended bit string untouched.

Across all thresholds the literal count is at most
\begin{equation}\label{eq:charge}
 \sum_{z\text{ literal in the full sequence}}w_z
 \le |\mathcal K|/\gamma.
\end{equation}
Indeed literal positions agree with those of the full sequence
restricted to the prefix, even though each record starts afresh.
The full-sequence literal nodes use disjoint fresh key sets.
The key sets must be identical each time a node occurs.

\subsection{Heavy records}
For each band represented in \(Y_{x,u}\) send its list from
Lemma~\ref{lem:merge}, prefixed by its length. Send one seed per
selected letter. For a given tuple fix one list per \((x,h)\)
and one seed per heavy \((x,y)\) before taking thresholds.
The weights determine the bands. Send bands in increasing order
and seeds in the order of the selected letters. A list length
uses a fixed width for integers from zero to \(D_0(8r+1)r\)
with \(D_0,r\) as in Lemma~\ref{lem:merge}. Every list
has length at most \(B^{O(1)}\) by \(m/h\le B^7\), and so each index
or length costs \(O(\log(2B))\) bits. For fixed \(x\), a band appears
at fewer than \(2h\) thresholds, and there are \(O(\log(2B))\) bands.
Hence the graph information per \(x\) costs at most
\[
 \sum_h 2h\,O\big((jm/h)\log^3(2B)\big)
       =O(jm\log^4(2B)).
\]
The seeds cost \(O(m\log(2B))\) more per \(x\).

At each selected \(y\), use only its own band to recover the images
in \(J_y\) as in Section~\ref{sec:merge}. Visit rows \(i=1,\ldots,s\).
The keys at \((i,y)\) are all \(\lambda\) such that row \(i\) has
entry \((l,d_b)\) at \(\lambda\), with \(l\in J_y\) and \(d_ba_lx=y\).
The third sampling requirement gives at least \(pw_{xy}/4\) keys.
For all of them,
\[
             g_\lambda x=a_i^{-1}b x=a_i^{-1}y .
\]
Thus the key value is fixed while \(x\) is fixed. The ordered nodes
are prefixes of a common list as \(u\) varies, including ties. Apply
\eqref{eq:charge} with \(|\mathcal K|=d\) and \(\gamma=p/4\).
The total heavy literal cost is at most \(4nd\nu/p\).

\subsection{Light records}
For every record with index \(S,u\), first send \(a_lx\) for all
\(x\in S\) and all \(l\). Across all such records this costs at most
\(2nsm\nu/q\). When \(v_{Sy}<U\) send all \(s\) inverse images of
\(y\) literally. A pair \(S,y\) of this kind occurs at most \(U\)
times, at total cost at most \(qnUs\nu\).

For \(v_{Sy}\ge U\), use keys \((\lambda,x)\) where \(x\in S\),
row \(i\) has entry \((l,d_b)\) at \(\lambda\), and \(d_ba_lx=y\).
We may use all such entries, including heavy ones. There are at least
\(pv_{Sy}/2\) keys by the fourth sampling requirement, each with
value \(g_\lambda x=a_i^{-1}y\). Including \(x\) in the key matters
because a permutation need not be constant on a block. Process these
nodes before the small-weight literal tail. Again the ordered nodes
form prefixes, so \eqref{eq:charge} with \(\gamma=p/2\) bounds the
remaining literal cost by \(2nd\nu/p\), since \(\sum_S d|S|=nd\).

\subsection{Closing the count}
For a fixed public record and index, field widths are fixed in advance
or follow from already decoded fields. Each variable list begins with
its count, and the literal decisions are reproducible. Hence a legal
bit string is parsed to a unique stopping point, independently of any
suffix. The distinct strings form a prefix-free code. A record
recovers the selected set and its columns even if another tuple
produces the same record. The sampled permutations occur only in the
proof of correctness.

Divide the total local bit count by \(m\). Adding the public cost and
applying Lemma~\ref{lem:adaptive}, the logarithm of the number of
tuples is bounded by
\begin{equation}\label{eq:budget}
 o(L)+O\left(n\tau+nj\log^4(2B)+nj\tau+
             \frac{ns\tau}{q}+\frac{qnUs\tau}{m}\right).
\end{equation}
Here we used \(d/p\le10jm\). The graph term is \(o(nj\tau)\), and
\(s/q\le B^{-3}\). When \(p<1\),
\[
 qsU/m\le B^5(100\tau/B^{12}+1/m)=o(1).
\]
When \(p=1\) and \(m>B^7\), this ratio is at most
\(B^5(100\tau+1)/m=O(B^{-1})\). For \(m\le B^7\) the last two terms
can be deleted. This proves Proposition~\ref{prop:joint}.

\begin{proof}[Proof of Theorem~\ref{th:container}]
Use the dictionaries of Section~\ref{sec:structure}.
The bound \(s\le4j^3|W|\) in \eqref{eq:pieces} implies \eqref{eq:B}
by \eqref{eq:gupta}. For each admissible tuple take
\[
                       Y=\bigcup_{l=1}^s Da_l .
\]
Then \(A\subseteq Y\) and \(|Y|\le s n^4\le n^5\) eventually.
The costs of choosing the dictionary and then the tuple are each
\(O(jL)\). Summing over \(s\) and \(m\) costs a further \(O(\log n)\)
bits. This proves the theorem with a single absolute \(a\), since
\(L\le2\ell\). When \(m\le n^2\), one has \(|P|\le n^3\) eventually
and uses Lemma~\ref{lem:kernels} with \(d=3\). Then \(|D|\le n^6\)
and \(|Y|\le n^7\), as asserted.
\end{proof}

\section{From containers to a random Cayley graph}\label{sec:prob}
For \(U\subseteq\Sn\) with \(|U|\ge2\), write \(o(U)\) for the number
of inversion orbits in \(\D(U)\setminus\{1\}\). The exact probability
and its useful upper bound are
\begin{equation}\label{eq:bad}
             2^{1-o(U)}\le2^{3/2-|\D(U)|/2}.
\end{equation}
An involution contributes one independent bit. A union bound on
witnesses needs no independence between different witnesses.

\begin{lemma}[Counting inside a small set]\label{lem:cfpy}
Let \(Y\) be a finite subset of a group. For integers \(k,\lambda\ge1\)
and \(64\lambda^2\le b\le 2^\lambda\), the number of \(b\)-sets
\(W\subseteq Y\) with \(|\D(W)|\le kb\) is at most
\begin{equation}\label{eq:local}
                  |Y|^{\floor{b/\lambda}+512k\lambda^2}(96k)^b.
\end{equation}
\end{lemma}
\begin{proof}
Fix a target \(W\) and a set \(B\subseteq W\) of size
\(\floor{b/\lambda}\ge b/(2\lambda)\). Sample each label of
\(\D(W)\) independently with probability \(p=64\lambda^2/b\).
The resulting set \(S\) has mean size at most \(64k\lambda^2\).
For fixed \(x\in W\) the labels \(y^{-1}x\), \(y\in B\), are distinct.
Write \(M_x\) for the number sampled among them. Then
\[
  \E 2^{-M_x}=(1-p/2)^{|B|}\le e^{-16\lambda},
  \qquad \Prb(M_x<10\lambda)\le 2^{10\lambda}e^{-16\lambda}.
\]
The sum of these failure probabilities is at most
\(2^{11\lambda}e^{-16\lambda}<1/2\), and the probability that
\(|S|>256k\lambda^2\) is at most \(1/4\). Fix a successful sample.

Record \(B\) by a list in \(Y\) and \(S\) by pairs from \(Y\)
representing its labels, padding the latter list by repetitions to
length \(256k\lambda^2\). The decoder removes repetitions and forms
the set of all \(x\in Y\) having at least \(10\lambda\) representations
as \(ys\) with \(y\in B,\ s\in S\). This set contains \(W\) and
has size at most \(|B||S|/(10\lambda)\le32kb\). It has at most
\(\binom{32kb}{b}\le (32ek)^b\le(96k)^b\) possible targets.
Multiplication by the number of lists proves \eqref{eq:local}.
\end{proof}

\begin{lemma}\label{lem:sparse}
If \(|A|=m\ge1\) in any group and \(r(r-1)\ge6m\), some
\(W\subseteq A\) has \(|W|\le r\) and \(|\D(W)|\ge3m/4\).
\end{lemma}
\begin{proof}
Begin with a singleton. If the current \(i\)-set has fewer than
\(3m/4\) differences, each \(w\) in it has at least \(m/4\)
choices \(a\in A\) giving a new \(w^{-1}a\). For some fixed \(a\)
there are at least \(i/4\) such \(w\), giving distinct new differences.
Then \(a\) lies outside the current set. Continuing to size \(r\)
if necessary would add at least \(r(r-1)/8\) differences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Write \(m=C\ell\), with \(C\) a fixed positive integer. We will choose
the lower bound on \(C\) independently of \(n\). Eventually \(m\le n^{3/2}\) and \(128T\le\tau^2\). The constant \(a\)
of Theorem~\ref{th:container} is fixed first. For sufficiently large
\(n\) we have \(m\ge64\), \(C\le T\) and
\(\log m\le 2T+1\), since \(\ell<2^{T+1}\).

\paragraph{Counting inside the containers.}
Use the auxiliary integer \(\lambda=960T\) in \eqref{eq:local}.
For \(\ell\le b\le m\) and \(1\le k\le128T\), eventually
\(64\lambda^2\le b\le 2^\lambda\). In a single container \(Y\)
of size at most \(n^5\), we have \(|Y|\le2^{15T}\), using
\(n\le\ell+1\). The exponent cost from the factor involving \(|Y|\)
in \eqref{eq:local} is at most
\[
 15T\left(\floor{b/\lambda}+512k\lambda^2\right)
 \le b/64+\ell .
\]
Indeed \(15T/\lambda=1/64\), and the other term is \(O(T^4)=o(\ell)\)
uniformly. Thus for \(1\le j\le128T\), the number of \(b\)-sets \(U\)
with \(|\D(U)|\le kb\) lying in some container at layer \(j\)
is at most
\begin{equation}\label{eq:inside}
       2^{aj\ell+b/64+\ell}(96k)^b .
\end{equation}

\paragraph{Counting in the whole group.}
For \(j>128T\), apply \eqref{eq:global} with \(m\) vertices and
doubling parameter \(j\). Since \(\log m\le2T+1\), an absolute
constant \(c\) bounds the number of \(m\)-sets \(A\) with
\(|\D(A)|\le jm\) by
\[
                 N^{c(j+T)}(2m)^{3m}.
\]
For instance \(c=100000\) works since
\(\floor{\log m}+1\le4T\). If \(C\ge64c\), the first
factor costs at most \(2\ell c(j+T)\le jm/16\) bits.
For \(T\ge4\), the second costs at most
\(3m(2T+2)\le jm/16\). Hence the whole count is at most \(2^{jm/8}\).

\paragraph{Choosing the constants.}
Fix \(u\ge2\) so large that \(\log(96j)\le j/16\) for all \(j\ge u\).
Take \(C_0\) so large that every \(C\ge C_0\) satisfies
\[
       C\ge\max\{64c,32(au+1)\},\qquad
       \log(96uC)\le C/16.
\]
Only now take \(n\) sufficiently large, in particular \(uC\le T\)
and \(\ell(\ell-1)\ge6m\). For \(u\le j\le128T\), use
\eqref{eq:inside} with \(b=m,\ k=j\). Its logarithm is at most
\[
       (aj+1)\ell+m/64+jm/16
       \le jm/32+jm/64+jm/16 \le jm/8.
\]
Combining the two counts gives at most \(2^{jm/8}\) possible
\(m\)-sets with \(|\D(A)|\le jm\) for every \(j\ge u\).

\paragraph{The union bound.}
For \(|\D(A)|>um\), let \(j=1+\floor{|\D(A)|/m}\).
Then \(u\le j\le m+1\) and \(jm/2\le|\D(A)|\le jm\).
By \eqref{eq:bad} each such layer contributes at most
\(2^{3/2-jm/8}\) to the probability of a bad set.

When \(|\D(A)|\le um\), Lemma~\ref{lem:sparse} with \(r=\ell\)
and padding within \(A\) give an \(\ell\)-set \(U\subseteq A\)
with \(3m/4\le|\D(U)|\le um\). A bad \(A\) forces \(U\) to be bad.
Count the witnesses in the containers at layer \(u\), taking
\(b=\ell,\ k=uC\) in \eqref{eq:inside}. Their logarithmic count is
at most
\[
         (au+1)\ell+\ell/64+\ell\log(96uC)
         \le m/32+m/64+m/16 \le m/8 .
\]
The entire small range thus contributes at most \(2^{3/2-m/4}\).

Summing these bounds gives, in particular, a failure probability
of at most \(4(m+3)2^{-\floor{m/8}}\), which tends to zero.
Every larger bad set contains a bad \(m\)-set. Fix one \(C\ge C_0\)
and enlarge the existence constant to cover the finitely many
remaining degrees \(n\ge2\).
\end{proof}

\paragraph{Scope.}
The conclusion concerns symmetric groups. The general conjecture for
all finite groups does not follow from Theorem~\ref{th:main}.
The constants from the structure input make this an asymptotic
argument. No practical numerical threshold for \(n\) is asserted.

\appendix
\section{Counting in the ambient group}\label{app:count}
\begin{lemma}[Global counting by directed exploration]\label{lem:global-exploration}
Let \(Y\) be a finite subset of a group, and let \(m\ge64\) and
\(k\ge1\) be integers. Put \(u=10000(k+\lfloor\log m\rfloor+1)\).
The number of \(m\)-sets \(A\subseteq Y\) with
\(|A^{-1}A|\le km\) is at most
\begin{equation}\label{eq:global}
                 |Y|^{2u+4k+1}m^{3m}.
\end{equation}
\end{lemma}
\begin{proof}
The exploration and merging argument draws on the method of
Conlon, Fox, Pham and Yepremyan \cite{CFPY}. We use directed pairs,
a finite potential for the exploration and a ternary generation rule.
Fix a target \(A\). The case \(k>m\) follows by counting all ordered
lists in \(Y^m\), so assume \(k\le m\).

\paragraph{Refining the labels.}
Label every ordered pair \((x,y)\in A^2\), including the diagonal, by
\(x^{-1}y\). Split the pairs of each label into classes of size
\(b=\lfloor m/k\rfloor\), with at most one smaller class per label.
Write \(f(x,y)\) for the refined label. The label universe \(D\)
has size at most \(m^2/b+km\le3km\). Each row has \(m\) different
labels and each label occurs in at most \(m/k\) rows.
For \(B\subseteq A\), let \(D(B)=f(B\times A)\). Call \(B\) rich
if \(2|D(B)|\ge |B|m\).

\paragraph{Fresh queries.}
Suppose \(B\) is rich and \(1\le j=|B|<k/32\). A vertex \(y\)
is eligible if its row contains at least \(m/2\) labels outside
\(D(B)\). Every eligible vertex lies outside \(B\) and can be
adjoined to \(B\) preserving richness. Counting incidences with
\(D(B)\), at most \(2|D(B)|/k\le 2jm/k\le m/8\) vertices are
ineligible. Deleting pairs ending at these vertices loses at most
\(jm/8\) labels. At least \(jm/2-jm/8\ge jm/4\) labels remain
from \(B\) to eligible vertices.

Take a single sample \(S\subseteq D\) with independent inclusion
probability \(p=64/m\). For \(U\subseteq D\) define \(P(B,U)\) to be
the probability that, on sampling just \(U\) at rate \(p\), the
vertices reachable from \(B\) along directed sampled edges contain
no rich subset of size at least \(k/32\). Paths of length zero
are allowed. For every nonempty rich \(B\), writing \(j=|B|\),
\(t=|D|-|U|\) and \(q=1-p/2\), we claim
\begin{equation}\label{eq:directed-budget}
                 2^{j+5}q^t P(B,U)\le1 .
\end{equation}
Induct on \(|U|\). The claim holds if \(j\ge k/32\), since then
\(P(B,U)=0\). If no label in \(U\) leads from \(B\) to an eligible
vertex, the fresh-query bound gives \(t\ge jm/4\). Consequently
\(2^{j+5}q^t\le 2^{j+5}\exp(-8j)\le1\).
Otherwise choose such a label \(g\) with eligible endpoint \(y\),
and put \(U'=U\setminus\{g\}\). Splitting the sample space on the
inclusion of \(g\) gives
\[
 P(B,U)\le (1-p)P(B,U')+pP(B\cup\{y\},U').
\]
Indeed, when \(g\) is included, every vertex reachable from
\(B\cup\{y\}\) using the other sampled labels is reachable from
\(B\) in the full sample. Apply the induction bounds with \(t+1\)
to both terms. Since
\((1-p)+p/2=q\), this gives \eqref{eq:directed-budget}.

Each singleton is rich, so the failure probability of each root on
sampling \(D\) is at most \(1/64\). The expected number of failures
is at most \(m/64\), and \(\mathbb E|S|\le192k\). By Markov's
inequality and a union bound there is a common sample of at most
\(400k\) labels with successful roots \(G\subseteq A\) satisfying
\(|A\setminus G|\le m/8\).

\paragraph{Growing a connected quarter.}
Take the undirected components generated by the sampled pairs on
\(A\), counting only components meeting \(G\). Every counted
component \(C\) contains a rich \(B\) of size at least \(k/32\).
This property persists as labels are added. If all counted components
have size less than \(m/4\), there are at least
\[
 |D(B)|-|B|\,|A\setminus(G\setminus C)|
        \ge |B|m/8\ge km/256
\]
labels from \(B\) to \(G\setminus C\). Each joins \(C\) to another
counted component. With \(h\) counted components, some label thus
touches at least \(h/768\) of them by such crossings. Add all pairs
of that label. The touched components merge in groups of at least
two, reducing the count to at most \((1-1/1536)h\).
After \(1536\) such steps the count at least halves. Since it remains
positive, within \(1536(\lfloor\log m\rfloor+1)\) additions there is
a component \(C\) of size at least \(m/4\). Forgetting the refinement,
we have used at most \(u\) original differences.

\paragraph{Ternary generation.}
Record one point of \(C\) and two representatives in \(A\) for each
of the differences used. Close under the rule \(xy^{-1}z\) whenever
the product lies in \(A\). This reaches all of \(C\), since each edge
can be traversed in either direction by interchanging its two
representatives. Whenever the current closure \(R\) misses an
\(a\in A\), adjoin \(a\) as a further seed and close again.
The \(|C|\) distinct differences \(b^{-1}a\), \(b\in C\), are all
new, since \(b^{-1}a=y^{-1}z\) for \(y,z\in R\) would force
\(a=by^{-1}z\in R\). At most \(4k\) extra seeds are needed.

Send the seeds as a list of length \(2u+4k+1\), padding by repetition.
Starting with their set, send the successive choices of triples that
generate \(A\), each by three indices into the current set in a fixed
order. Pad to \(m\) steps by triples \((x,x,x)\). This gives at most
\(m^{3m}\) continuations per seed list. The decoder simply evaluates
the transmitted triples and need not test membership in \(A\).
\end{proof}

\section{Formal statement and scope}\label{app:lean}
The public statement \texttt{SymmetricRamseyTarget} in
\texttt{verification/Target.lean} imports only Mathlib.
Write \(\Omega_n\) for the set of all inversion-invariant Boolean
functions on the nonidentity permutations and \(E_{n,m}\) for the
functions admitting a bad set of size at least \(m\). The first
conjunct is the integer inequality
\[
  |E_{n,m}|\,2^{\floor{m/8}}\le4(m+3)|\Omega_n|
\]
with the quantifiers of Theorem~\ref{th:main}. The second conjunct
states the existence of a colouring for each \(n\ge2\) with a
single common constant. The code in \texttt{Plain.lean} identifies
the orbit experiment with the uniform distribution on \(\Omega_n\)
by a bijection preserving the bad event.

The formalisation first proves an implication, \texttt{Ramsey.main},
from the signed-word statement of Section~\ref{sec:structure}.
The separate bridge \texttt{IndependentBridge.lean} obtains this input
from \texttt{BGT.theorem11Quasipoly} in Gupta's formalisation.
The joint build with Lean~4.36.0 then checks the closed theorem
\[
   \texttt{Ramsey.alon\_symmetric : SymmetricRamseyTarget}.
\]
The transitive axiom check lists only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The two counting arguments are proved within the project.
The formal container argument treats the required range
\(m=C\ell\), \(1\le j\le128T\). The broader ranges stated in
Theorem~\ref{th:container} and immediately after it are proved
on paper. The repository includes the upstream revision, build
instructions and audit logs.
\paragraph{The two-stage count used in the formalisation.}
Here is the variant for kernels of order at most \(B=n\tau^{30}\)
needed at the Ramsey scale. We take \(t=\tau^{40}\), with \(\tau\)
of order \(\log n\). If a subgroup \(F\le S_n\) has order below \(t\),
its complete table costs \(O(t^2\log t)\) bits. Otherwise choose
\(H\le F\) of minimal order at least \(t\). A stabiliser of a point
moved by \(H\) lies in a maximal proper subgroup \(K<H\). Then
\(|K|<t\), \([H:K]\le n\), and \(H\) is generated by \(K\) and any
one element of \(H\setminus K\).

Record \(K\) by its table. For the extension \(K\le H\), put
\(v=[H:K]\). Use the transversal encoding in the proof of
Lemma~\ref{lem:kernels}, with one saving. For all the old generators
together, the index coordinates of the pairs \((j,z)\) constitute
one labelled action of \(K\) on \(v\) letters. It costs
\(O(v\log(2v|K|))\) bits. The second coordinates for the old generators
cost \(O(v\log^2(2|K|))\) bits. The one new generator costs
\(O(v\log(2|H|))\) bits. Together these are \(O(n\log n)\).
For the extension \(H\le F\), one has \([F:H]\le B/t\).
Even recording both coordinates for each element of a generating list
of \(F\) costs \(O((B/t)\log^2(2B))=O(n\log n)\) bits. Finally use
the labelled-action bound for \(F\). This proves the required
specialisation independently of the more general chain count.

\clearpage
\subsection*{End-to-end Lean verification of Theorem~\ref{th:main}}
\noindent\textbf{Lean project}\quad
\url{https://github.com/BangzhuLi/RamseySn}

Lean~4 verifies the probability bound and the existence claim in Theorem~\ref{th:main}.
The closed theorem
\texttt{Ramsey.alon\_symmetric} has type \texttt{SymmetricRamseyTarget}.
It incorporates Gupta's formalised structure theorem and has no remaining
hypotheses. For Theorem~\ref{th:container}, the formalisation covers the
special case needed for Theorem~\ref{th:main}.

The file \texttt{verification/Target.lean} imports only Mathlib.
The first conjunct bounds the fraction of admissible colourings with
a bad set of size at least \(m\). The second gives one constant for
all \(n\ge2\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.40\linewidth}>{\raggedright\arraybackslash}p{0.54\linewidth}@{}}
\hline
\textbf{Argument} & \textbf{Entry points in the repository}\\
\hline
External structure theorem &
\texttt{external/IndependentBridge.lean}, \texttt{external/ApplyGupta.lean}\\
Dictionary and kernel count &
\texttt{Ramsey/GuptaBridge.lean}, \texttt{Ramsey/Model.lean}\\
Projection and recovery &
\texttt{Ramsey/Adaptive.lean}, \texttt{Ramsey/Decoder.lean}\\
Combining the estimates &
\texttt{Ramsey/Tight.lean}, \texttt{Ramsey/Conclusion.lean}\\
Probability space and target &
\texttt{Ramsey/Precise.lean}, \texttt{verification/Plain.lean}\\
Closed theorem and type check &
\texttt{external/Linked.lean}, \texttt{verification/ExactAudit.lean}\\
\hline
\end{tabular}
\end{center}

\paragraph{Axiom audit.}
The \href{https://github.com/BangzhuLi/RamseySn/blob/0010044342c6ae18a6a8527dbc1dd4e7d1a7977e/evidence/exact-audit.txt}{dependency audit}
for \texttt{Ramsey.alon\_symmetric}
lists only the three standard Lean axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The Lean kernel checked the exported proof and its dependencies
starting from an empty environment. The
\href{https://github.com/BangzhuLi/RamseySn/blob/0010044342c6ae18a6a8527dbc1dd4e7d1a7977e/VERIFICATION.md}{verification instructions}
give the pinned dependencies and commands to reproduce these checks.

\paragraph{Provenance.}
Bangzhu Li coordinated the project and selected research directions.
Li attributes the new proof arguments, the manuscript and the project's
Lean code to GPT-6.3 Astra Pro. The work used OpenAI's ChatGPT and
Codex for proof search, counterexample searches and automated checks.
The present text makes no claim of independent human verification or
priority. The repository documents the scope of the checks and the
external dependencies.

\end{document}